\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\tr}{tr}

\title[Separating strong commonness from Sidorenko's inequality]{Separating strong commonness from Sidorenko's inequality on long subdivisions}
\author{Thomas Shanahan}
\date{28 December 2026}
\thanks{ORCID \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}. Thomas Shanahan directed this research. AI systems assisted with mathematical arguments, drafting, verification programs and error checking. The manuscript has not been peer reviewed. Computational checks cover selected finite instances and identities.}
\hypersetup{pdfauthor={Thomas Shanahan},pdftitle={Separating strong commonness from Sidorenko's inequality on long subdivisions}}
\begin{document}

\begin{abstract}
We show that long, nearly equal even subdivisions of $K_4$ satisfy the actual-density multicolour inequality $\sum_{i=1}^r t(F, W_i) \ge \sum_{i=1}^r p_i^{e(F)}$ for every fixed number of colours $r \ge 2$, uniformly over all colourings and all colour densities, including arbitrarily small colour classes. Taking opposite pairs of edges to have lengths $L, L+2, L+4$, a counterexample theorem of Li and Xu shows that these bipartite graphs $H_L$ fail Sidorenko's inequality. Bipartite common graphs without the Sidorenko property were given in recent unrefereed notes \cite{M1,M2,Chen,Chen2,B} by adjoining or attaching many short cycles ($C_4$ or $C_{12}$); those in \cite{M1,M2,Chen,Chen2} are strongly common, and \cite{M1,Chen} also give examples passing any prescribed finite list of ordinary multicolour commonness tests. The graphs $H_L$ here require no such padding: they are planar, two-connected, bipartite, of maximum degree three, and of arbitrarily large girth ($3L+6$), and they satisfy the actual-density inequality for $r \ge 3$ colours rather than only ordinary $r$-commonness or two-colour strong commonness. Quantitatively, we establish ordinary $r$-commonness through $L^{1/60}/2$ colours (for the exact interval $2 \le r < k_L$), the actual-density inequality through $(1-o(1))\log_2\log L$ colours, Sidorenko's inequality with forcing at all densities $p \ge L^{-1/60}$, and off-diagonal $(p_0, 1-p_0)$-commonness of $(H_L, H_L)$ for every $p_0 \in [2L^{-1/60}, 1-2L^{-1/60}]$. The last statement gives unpadded, quantitative examples for the second part of Question~1.5 of Behague, Morrison, and Noel \cite{BMN1}; the two parts of that question were distinguished earlier in an unrefereed preprint of Chen \cite{Chen2}. Finally, we give a short, self-contained proof of the equal-length special case of a theorem of Noel \cite{NoelQ35} on strongly common theta graphs with one long odd path, together with a girth-$12$ counterexample showing that having even girth ($c > a$) alone does not suffice.
\end{abstract}

\maketitle

\section{Statements, context, and the order of the quantifiers}\label{sec:intro}

Use symmetric measurable kernels $W$ on the square of a probability space, with $0 \le W \le 1$ (a \emph{graphon}). Write
\[
 t(F,W)=\E\prod_{uv\in E(F)}W(X_u,X_v),\qquad
 p(W)=\E W(X,Y)
\]
with independent samples for distinct vertices. For a palette of $r$ colours take nonnegative kernels $W_1,\dots,W_r$ summing to the constant kernel $J = 1$, and put $p_i = p(W_i)$. For $e = e(F)$ consider the \emph{actual-density $r$-colour inequality}
\begin{equation}\label{eq:actual-density}
 \sum_{i=1}^r t(F,W_i)\ \ge\ \sum_{i=1}^r p_i^e .
\end{equation}
For $r=2$ this is \emph{strong commonness} \cite{BMN2,LN}. For general $r$ we write out \eqref{eq:actual-density} to avoid ambiguity about terminology. By convexity of $t \mapsto t^e$, inequality \eqref{eq:actual-density} implies \emph{ordinary $r$-commonness}, with uniform benchmark $r^{1-e}$. \emph{Sidorenko's inequality} asks for $t(F,W) \ge p(W)^e$ for every single graphon $W$. For $p_0 \in (0,1)$ and $q_0 = 1-p_0$, a pair $(H,H)$ is \emph{$(p_0, q_0)$-common} in the off-diagonal sense of Behague, Morrison, and Noel \cite[Definition~1.1]{BMN1} if
\[
 \frac{t(H,W)}{e(H)p_0^{e(H)-1}}+\frac{t(H,1-W)}{e(H)q_0^{e(H)-1}}\ \ge\ \frac{p_0}{e(H)}+\frac{q_0}{e(H)}=\frac{1}{e(H)}
\]
for every graphon $W$, equivalently $p_0^{1-e(H)}t(H,W)+q_0^{1-e(H)}t(H,1-W)\ge 1$. All statements concern finite pattern graphs, with host size tending to infinity for the equivalent asymptotic counting formulations.

Let $F(\ell)$ replace each edge $a$ of $K_4$ by a path of length $\ell_a$ with all internal vertices new and distinct.

\begin{theorem}\label{thm:main-fixed-r}
Fix any integer $R \ge 2$. Suppose the lengths are even, $L = \min_a \ell_a \to \infty$, and $\max_a \ell_a / L \to 1$. For all sufficiently late members of the sequence, \eqref{eq:actual-density} holds simultaneously for $2 \le r \le R$ and every palette of those sizes. Moreover, for every fixed $\alpha > 0$, eventually
\begin{equation}\label{eq:density-floor}
 t(F(\ell),W)\ge p(W)^{e(F(\ell))}\qquad\text{whenever }p(W)\ge\alpha.
\end{equation}
The host and colour densities may vary along the sequence.
\end{theorem}

We note that Sidorenko behaviour above a density floor (as in \eqref{eq:density-floor} and Theorem~\ref{thm:growing-r} below) is not a new general phenomenon: an unrefereed draft by Noel \cite{NoelP32} already establishes strong commonness and a one-colour density-floor Sidorenko bound for long bipartite M\"obius ladders. Here \eqref{eq:density-floor} is proved directly for nearly equal even subdivisions of $K_4$ and feeds into the actual-density multicolour descent of Sections~\ref{sec:fixed-r} and~\ref{sec:growing-r}.

\medskip
\noindent\textbf{External theorem used for the negative side.}
Li and Xu \cite[Theorem~B]{LX} (unrefereed AI-assisted preprint, version \texttt{hexagon:2612.01621v1}, 13 December 2026) give, for any three pairwise distinct positive integer lengths $a,b,c$ satisfying the strict triangle inequalities ($2\max(a,b,c) < a+b+c$), a sequence of finite symmetric nonnegative kernels $P_j$ of constant row mean one with
\[
 t(H(a,b,c),P_j)\to 1-\eta < 1
\]
for some $\eta > 0$. Here $H(a,b,c)$ has constant lengths on the three perfect matchings of $K_4$, one length per matching. We use only the existence of one finite symmetric nonnegative kernel $P$ of row mean one with $t(H(a,b,c),P) < 1$. Their theorem is an external mathematical input; we do not reprove their construction, and while its public Lean~4.30.0 source was inspected for absence of \texttt{sorry} and custom axioms, it was not rebuilt here. Distinctness of the three lengths is essential: uniform even subdivisions $H(a,a,a)$ satisfy Sidorenko's inequality by earlier work on subdivisions of $K_4$ and KNRS graphs \cite{CKLL,ILL,CLM}. All positive commonness, stability, and forcing statements in this paper are proved directly.

\begin{corollary}\label{cor:unpadded}
For each integer $R \ge 2$, for every sufficiently large even $L$, the graph
\[
 H_L=H(L,L+2,L+4)
\]
satisfies \eqref{eq:actual-density} for every $2 \le r \le R$ and fails Sidorenko's inequality. It has $6L+12$ edges, $6L+10$ vertices, girth $3L+6$, and cycle rank three. It is planar, two-connected, and bipartite, with just four vertices of degree three and all others of degree two.
\end{corollary}

\begin{proof}
For even $L \ge 4$, the lengths $L, L+2, L+4$ are distinct and satisfy $L+4 < 2L+2$. Apply Theorem~\ref{thm:main-fixed-r} and \cite[Theorem~B]{LX}, scaling $P$ down by $\max P$ to obtain a graphon of positive mean failing Sidorenko's inequality. Every cycle of $H_L$ comes from a triangle or a quadrilateral of $K_4$; the four triangles all have length $3L+6$, whereas every quadrilateral has length $4L+4$, $4L+8$, or $4L+12$, all strictly larger than $3L+6$ for $L \ge 4$. The remaining graph properties follow by subdivision, with the four original vertices of $K_4$ lying in one bipartition class.
\end{proof}

\medskip
\noindent\textbf{Priority and literature context.}
Grzesik, Lee, Lidick\'y, and Volec \cite[Introduction, p.~908]{GLLV} asked whether every bipartite common graph satisfies Sidorenko's conjecture (without imposing connectedness); Versteegen \cite[Section~1]{V} likewise asked for a strongly common bipartite graph not known to be Sidorenko, and Lee and Noel \cite{LN} recorded that no such graph was known. Kr\'a\v{l}, Noel, Norin, Volec, and Wei \cite[Theorem~2, Section~4]{KNNVW} proved that a graph is Sidorenko if and only if it is ordinarily $k$-common for \emph{all} integers $k \ge 2$. Following OpenAI's disproof of Sidorenko's conjecture \cite{O}, at least five public unrefereed notes appeared in November--December 2026 answering the GLLV question negatively, two of them also separating any finite list of ordinary palette sizes from Sidorenko's inequality:
\begin{itemize}
\item \texttt{mxym/math} PR~\#46 \cite{M1} (18 November 2026) adjoins $2^{650}$ disjoint copies of $C_4$ to OpenAI's $35$-vertex incidence graph, obtaining a disconnected strongly common non-Sidorenko bipartite graph and, for each fixed $k$, a disconnected example that is ordinarily $j$-common for $2 \le j \le k$.
\item \texttt{mxym/math} PR~\#49 \cite{M2} (18 November 2026) attaches a bouquet of $2^{3850}$ copies of $C_4$ across a single bridge, obtaining a connected (but not two-connected) strongly common non-Sidorenko bipartite graph.
\item Chen Jingzhi \cite{Chen} (Zenodo \texttt{25468752}, 21 December 2026) uses the same bridge-and-$C_4$-bouquet construction to obtain, for every $k \ge 2$, a connected bipartite graph that is strongly common and ordinarily $j$-common for $2 \le j \le k$, yet not Sidorenko.
\item \texttt{badge1729/bipartite-common-sidorenko} \cite{B} (21 December 2026) adjoins $N = (2^{85}+1)2^{194}$ disjoint copies of $C_{12}$ to Li--Xu's $H(3,4,5)$, giving a disconnected common non-Sidorenko bipartite graph with an accompanying Lean~4.30.0 project.
\item A second preprint of Chen Jingzhi \cite{Chen2} (Zenodo \texttt{25684761}, 27 December 2026) adjoins disjoint copies of $C_4$ to OpenAI's incidence graph. For every $0 < \varepsilon < 1/2$ it obtains a disconnected strongly common non-Sidorenko bipartite graph $G$ such that $(G,G)$ is $(p,1-p)$-common for all $p \in [\varepsilon, 1-\varepsilon]$. It uses this to distinguish the two parts of Question~1.5 of \cite{BMN1} (see Section~\ref{sec:corollaries}).
\end{itemize}
All five earlier constructions rely on adjoining or attaching large numbers of short cycles ($C_4$ or $C_{12}$), and none establishes the actual-density inequality \eqref{eq:actual-density} for $r \ge 3$ colours on a non-Sidorenko graph. What Corollary~\ref{cor:unpadded} and Theorems~\ref{thm:main-fixed-r} and~\ref{thm:growing-r} contribute beyond these earlier notes is: (i) \emph{unpadded} examples that are planar, two-connected, of maximum degree three, and of arbitrarily large girth; (ii) the \emph{actual-density} multicolour inequality \eqref{eq:actual-density} for $r \ge 3$ including arbitrarily sparse colours; and (iii) explicit quantitative palette, forcing, and off-diagonal commonality ranges for these unpadded graphs (Sections~\ref{sec:growing-r} and~\ref{sec:corollaries}).

\medskip
\noindent\textbf{Finiteness and monotonicity of the failing palette size.}
Each individual $H_L$ in Corollary~\ref{cor:unpadded} fails ordinary $r$-commonness for every sufficiently large $r$, by the following direct version of the argument of \cite[Section~4]{KNNVW}. Let $P$ be a finite mean-one kernel with $t(H_L, P) < 1$ from \cite[Theorem~B]{LX}. For $r \ge \max P$, take $W_1 = P/r$ and $W_i = (J - P/r)/(r-1)$ for $2 \le i \le r$. All colour densities equal $1/r$. Multiplying the left-hand side of \eqref{eq:actual-density} by $r^e$ gives
\[
 t(H_L,P)+(r-1)t\bigl(H_L,J+(J-P)/(r-1)\bigr)
 =t(H_L,P)+r-1+O_{P,H_L}(1/r)<r
\]
for large $r$, since the linear term in $(J-P)/(r-1)$ vanishes by the mean-one condition $\E(J-P) = 0$. Moreover, ordinary $r$-commonness is \emph{downward closed} in $r$: if a graph $F$ with $e = e(F)$ edges fails ordinary $k$-commonness on a palette $(W_1,\dots,W_k)$ with $\sum_{i=1}^k t(F,W_i) < k^{1-e}$, then for every integer $\ell > k$ the $\ell$-colour palette
\[
 \Bigl(\frac{k}{\ell}W_1,\dots,\frac{k}{\ell}W_k,\underbrace{\frac{1}{\ell}J,\dots,\frac{1}{\ell}J}_{\ell-k\text{ copies}}\Bigr)
\]
sums to $J$ and satisfies
\[
 \sum_{i=1}^\ell t(F,\widetilde W_i)
 = \left(\frac{k}{\ell}\right)^e\sum_{i=1}^k t(F,W_i) + (\ell-k)\ell^{-e}
 < \left(\frac{k}{\ell}\right)^e k^{1-e} + (\ell-k)\ell^{-e}
 = \ell^{1-e}.
\]
Hence the first failing ordinary palette size $k_L$ exists, is finite, tends to infinity with $L$, and $H_L$ is ordinarily $r$-common for the \emph{exact} range $2 \le r < k_L$ (see Corollary~\ref{cor:ordinary-range}).

\begin{theorem}[Equal-length case of Noel \cite{NoelQ35}]\label{thm:theta}
Fix even $a \ge 2$ and an integer $d \ge 2$. Join two vertices by $d$ internally disjoint paths of length $a$ and one further internally disjoint path of odd length $c$. For every sufficiently large odd $c$ this graph $\Theta(a,\dots,a,c)$ satisfies \eqref{eq:actual-density} for $r=2$ (i.e., is strongly common).
\end{theorem}

Here the graph has an odd cycle of length $a+c$, girth $2a$ whenever $c > a$, cycle rank $d$, and is two-connected, planar, and three-chromatic (with maximum degree three when $d=2$). We emphasize priority clearly: Theorem~\ref{thm:theta} is the equal-length special case of a more general theorem stated in an unrefereed AI-assisted draft note by Jonathan A.\ Noel \cite{NoelQ35} (TeX dated 19 November 2026, posted 14 December 2026), which proves strong commonness for theta graphs $\Theta(d_1,\dots,d_d,c)$ with \emph{arbitrary} fixed even lengths $d_1,\dots,d_d$ and large odd $c$ (as well as a parity classification). Connected non-bipartite strongly common graphs of arbitrary connectivity and chromatic number have also been constructed in unrefereed drafts by Noel \cite{NoelP31} (19 November 2026, blow-ups of triangle-free graphs) and Chen and Lin \cite{CL} (\texttt{hexagon:2612.05846v1}, 22 December 2026, every even girth, chromatic number $r \ge 2$, and connectivity $k \ge 1$), extending Le's disjoint-union result \cite{Le} and consistent with the odd-girth obstruction of Chen and Ma \cite{CM} and Versteegen \cite[Corollary~1.2]{V}. Section~\ref{sec:theta} is included as a short, self-contained alternative proof of the equal-length case using the Kim--Lee trace-derivative interpolation \cite{KL,Le}, together with an explicit girth-$12$ counterexample $(a=6, d=2, c=7)$ showing that $c > a$ alone does not guarantee strong commonness.

\section{Finite operator conventions}\label{sec:conventions}

It suffices to prove the positive inequalities on arbitrary finite probability spaces with positive atom weights. Step approximations by common finite partitions preserve colour sums and densities. They converge in $L^1$ by approximation with rectangle simple functions, and telescoping bounds the change in $t(F,\cdot)$ by $e(F)$ times the $L^1$ error. The uniform claims are used for each fixed pattern before taking a step limit. For finite graphs, maps with vertex coincidences contribute $O_F(1/n)$ in probability. Conversely, sample independent vertex labels and, conditionally on the labels, independent edge colours according to the kernels. On injective maps the expectations equal the kernel counts, and pairs on disjoint vertex sets are independent, giving variance $O_F(1/n)$ for the normalized counts. This also transfers strict deficits to finite simple hosts.

Write $Af(x) = \E_y A(x,y)f(y)$, use probability weights for all inner products, and let powers denote operator composition. The symbol $J$ is also the orthogonal projection to constants, and $\one$ denotes the constant function $1$. The operator norm is $\|\cdot\|_\op$, the Hilbert--Schmidt norm is $\|\cdot\|_2$ on kernels, and $\|\cdot\|_\infty$ on kernels means the largest absolute entry. For a nonnegative symmetric kernel $W$ of mean $p > 0$, let $\lambda = \|W\|_\op \ge p$. There is a nonnegative unit eigenvector $v$ of eigenvalue $\lambda$, obtained by maximizing the quadratic form after taking absolute values. Put
\[
 A=W/\lambda,\qquad V=v\otimes v,\qquad R=A-V,\qquad
 \mu=\|R\|_\op,\qquad z=\|v-\one\|_2 .
\]
Then $RV = VR = 0$ and $A^s = V + R^s$ for positive integers $s$, even with a tied top eigenvalue. In this notation
\begin{equation}\label{eq:op-row-bounds}
 \|W-pJ\|_\op\le 2\lambda(\mu+2z),\qquad
 \|W\one-p\one\|_2\le 2\lambda z.
\end{equation}
Indeed $\|V-J\|_\op \le 2z$, so $\|W-\lambda J\|_\op \le \lambda(\mu+2z)$ and $|p-\lambda| \le \lambda(\mu+2z)$, giving the first estimate. For the second, $W\one-p\one$ is the orthogonal projection of $W\one-\lambda\one = W(\one-v)+\lambda(v-\one)$ onto $\one^\perp$, whose $L^2$ norm is at most $2\lambda z$.

\section{A uniform estimate for long paths}\label{sec:lemma4}

The important hypothesis in the next lemma bounds a \emph{fixed power}, so the original normalized kernel can have arbitrarily large entries. Put $m = \sum_a \ell_a$ and $h = 3\max_a \ell_a$, so $h/m \to 1/2$.

\begin{lemma}\label{lem:long-paths}
Fix a positive integer $s$ and $D \ge 1$. Along any sequence of even lengths $\ell$ as in Theorem~\ref{thm:main-fixed-r}, eventually, uniformly in all kernels $W$ satisfying $\|A^s\|_\infty \le D$,
\begin{equation}\label{eq:lemma4-main}
 t(F(\ell),W)\ \ge\ \lambda^m\bigl\{1+\tfrac{1}{10}(z^2+\mu^h)\bigr\} .
\end{equation}
Here the constant $1/10$ is absolute; only the starting point along the sequence may depend on $s$ and $D$.
\end{lemma}

\begin{proof}
We have $\|v\|_\infty \le D$ by $A^s v = v$ and Cauchy--Schwarz. For $l > 2s$,
\[
 \|A^l\|_\infty\le D^2,\qquad
 \|R^l\|_\infty\le D^2\mu^{l-2s},
\]
by sandwiching the middle power between rows of $A^s$ (noting that the rows of $R^s = A^s(I-V)$ are orthogonal projections of rows of $A^s$, so their $L^2$ norms are also at most $D$). Suppress $\lambda^m$ for the proof. Integrating the internal vertices gives six kernels $A^{\ell_a}$ on the edges of the tetrahedron $K_4$.

First suppose $\mu^L$ is bounded below by a positive constant along a subsequence. Replace all six powers by $P = A^L$. Each entry changes by $o(1)$ uniformly. Indeed, use the sandwich and maximize $x^{L-2s}(1 - x^{\ell_a - L})$ on $[0,1]$: since $\ell_a - L$ is even, absolute eigenvalues suffice, and writing $1 - x^k = (1-x)\sum_{j=0}^{k-1} x^j$ gives a maximum at most $(\ell_a - L)/(L - 2s + 1) = o(1)$. Telescoping over the six edges gives $o(1)$ total error.

The kernel $P$ is nonnegative, positive semidefinite (since $L$ is even), and of operator norm one. We claim
\begin{equation}\label{eq:k4-trace}
 t(K_4,P)\ge(\tr P^3)^3\ge(1+\mu^{3L})^3.
\end{equation}
Fix $x$, let $d_x = \E_y P(x,y)$, and form the kernel $B_x(y,z) = \sqrt{P(x,y)}\,P(y,z)\,\sqrt{P(x,z)}$. The rooted count is $\tr B_x^3$. Since $B_x$ is positive semidefinite, this is at least the cube of its Rayleigh quotient at $\sqrt{P(x,\cdot)}$, namely $(P^3(x,x)/d_x)^3$, interpreted as zero when $d_x = 0$ (in which case the whole row vanishes). Integrate over $x$ and apply H\"older's inequality with exponents $3$ and $3/2$ to $\E_x P^3(x,x)$, using $\E d_x^{3/2} \le (\E d_x^2)^{3/4} = \|P\one\|_2^{3/2} \le 1$. This proves \eqref{eq:k4-trace}. In fact a second lower bound is
\begin{equation}\label{eq:k4-perron}
 t(K_4,P)\ge\left(\frac{\E v^3}{\|v\|_{3/2}}\right)^3
 \ge (1+z^2/2)^3 .
\end{equation}
Indeed, the domination $P \succeq V = v\otimes v$ in positive semidefinite order gives $B_x \succeq w_x \otimes w_x$ where $w_x(y) = \sqrt{P(x,y)}\,v(y)$ has $\|w_x\|_2^2 = (P v^2)(x)$, so $\tr B_x^3 \ge ((P v^2)(x))^3$. Pairing $P(v^2)$ with $v$, applying H\"older's inequality with exponents $3$ and $3/2$, and using $Pv = v$, $\|v\|_{3/2} \le \|v\|_2 = 1$, and the identity $\E v^3 - 1 = \E[(v-1)^2(v+1/2)] \ge z^2/2$ (which uses $\E v^2 = 1$ and $v \ge 0$) establishes \eqref{eq:k4-perron}.

Since $(1+\mu^{3L})^3 \ge 1+3\mu^{3L}$ and $(1+z^2/2)^3 \ge 1+\frac{3}{2}z^2$, averaging \eqref{eq:k4-trace} and \eqref{eq:k4-perron} with weights $1/3$ and $2/3$ shows that
\[
 t(K_4,P)\ge \max\bigl((1+\mu^{3L})^3,\,(1+z^2/2)^3\bigr)
 \ge \tfrac{1}{3}(1+3\mu^{3L})+\tfrac{2}{3}(1+\tfrac{3}{2}z^2)
 = 1+z^2+\mu^{3L}\ge 1+z^2+\mu^h .
\]
Subtracting the $o(1)$ telescoping error gives \eqref{eq:lemma4-main} with constant $1/10$ in this regime, since $z^2 + \mu^h \ge \mu^h$ stays bounded below.

Now suppose $\mu^L \to 0$. Write $u = D^2\mu^{L-2s} = o(1)$ and expand the six factors $A^{\ell_a} = V + R^{\ell_a}$ into $64$ terms indexed by subsets of $E(K_4)$. The empty-subset term is $(\E v^3)^4 \ge (1+z^2/2)^4 \ge 1+2z^2$. Every single-edge term is nonnegative because $R^{\ell_a}$ is positive semidefinite (since $\ell_a$ is even). Any forest with two or three edges has at least two leaves. At a leaf the unused incident edges contribute $v^2$, and since $R^{\ell_a}v = 0$, integration against the residual permits replacing $v^2$ by $v^2 - v$. The $L^1$ norm of this difference satisfies $\E|v^2 - v| \le \|v\|_2 \|v - \one\|_2 = z$ by Cauchy--Schwarz. Bounding every remaining factor gives a total absolute forest cost $O_D(z^2 u^2)$.

For each of the four residual triangles of total length $l$ (note $l$ is even and $l \le h$), its term is $\E v^3$ times the triangle integral with one $v$ at each corner. Replacing these three corner factors by $\one$ costs $O_D(zu^3)$ by telescoping, while the remaining integral is $\tr R^l \ge \mu^l \ge \mu^h$ since $l$ is even and $R^l \succeq 0$. All terms with at least four residuals cost $O_D(u^4)$. Finally $zu^3 \le \frac{1}{2}z^2 u^2 + \frac{1}{2}u^4$, and
\[
 \frac{u^4}{\mu^h}=D^8\mu^{4L-8s-h}\longrightarrow 0
\]
when $\mu > 0$, because $4L - 8s - h = (1+o(1))L \ge L/2$ eventually. If $\mu = 0$ all residual terms vanish. These estimates give \eqref{eq:lemma4-main} with constant $1/10$ in the second regime as well. Any sequence violating \eqref{eq:lemma4-main} would have a subsequence falling into one of the two regimes, which proves uniformity.
\end{proof}

In particular, \eqref{eq:density-floor} follows by taking $s = 1$ and $D = 1/\alpha$ for $\alpha \le 1$, since $A = W/\lambda \le 1/\lambda \le 1/\alpha$. Note that the lower bound \eqref{eq:lemma4-main} even uses the spectral radius $\lambda$ in place of the edge density $p$.

\section{Passing the estimate down a palette}\label{sec:fixed-r}

A colour of vanishing density can fail Sidorenko's inequality on its own. We control powers of the sum of the remaining colours, measuring errors on the scale of the largest individual deficit.

\begin{proof}[Proof of Theorem~\ref{thm:main-fixed-r}]
Suppose \eqref{eq:actual-density} fails along an infinite sequence of lengths with $r$ fixed, passing to a subsequence. Sort the positive densities in decreasing order, dropping zero colours, and pass to a further subsequence on which the number of positive colours (still denoted $r \ge 2$) is fixed. Let
\[
 \Delta=\max_i\{p_i^m-t(F,W_i)\}>0,\qquad d=\Delta^{1/m}.
\]
Fix a maximizing index $i_*$ along a further subsequence. In particular $p_{i_*} \ge d$. For every colour $i$,
\begin{equation}\label{eq:surplus-cap}
 t(F,W_i)\le p_i^m+r\Delta,
\end{equation}
since the total available deficit across the other colours is at most $(r-1)\Delta < r\Delta$. We will show that the deficit at $i_*$ is $o(\Delta)$, a contradiction.

Pass to limits of consecutive density ratios and group consecutive colours whose ratios stay bounded away from zero. Within a group the ratio of largest to smallest density is bounded. Between consecutive groups, if $a$ is the \emph{smallest} density of the old group and $b$ is the \emph{largest} density of the next group, then $b/a \to 0$. Stop with the group containing $i_*$. At each transition we have $b \ge d$. Implicit constants in $O(\cdot)$ and $o(\cdot)$ below may depend on the limiting positive ratios and group index, never on the size of the probability space.

We keep the original probability measure. At each transition we may zero all remaining colours on pairs incident to a discarded set. Write $X_i$ for colour $i$ after all discards made so far. At entry to a group with largest density $b$, write $S$ for the sum of all remaining $X_i$ (including lower groups) and $u$ for the sum of their \emph{original} densities. We maintain three properties:
\begin{enumerate}
\item The normalized sum $S/b$ has bounded row sums and a power of fixed positive integer length $s$ with bounded entries.
\item For each remaining colour the loss in mean from all previous discards is nonnegative and at most $b\,o((d/b)^m/m)$.
\item If an earlier group exists and its smallest density is $a$, then
\begin{equation}\label{eq:S-bounds}
 \|S-uJ\|_\op=O\bigl(a(d/a)^{3/2}\bigr),\qquad
 \|S\one-u\one\|_2=O\bigl(a(d/a)^{m/2}\bigr).
\end{equation}
\end{enumerate}
Initially $S = J$, $u = 1$, $b \ge 1/r$, and $s = 1$, so all three properties hold trivially.

For colours $i$ of the current group, within-group comparability and Property~(2) yield $p(X_i) = (1-o(1))p_i$, and
\[
 0\le p_i^m-p(X_i)^m\le m b^{m-1}(p_i-p(X_i))=o(\Delta).
\]
Since $0 \le X_i \le S$ entrywise and $\lambda_i = \|X_i\|_\op \ge p(X_i)$, Property~(1) bounds the entries of $(X_i/\lambda_i)^s$ by a fixed constant. Apply Lemma~\ref{lem:long-paths} (equation~\eqref{eq:lemma4-main}). \emph{If the current group contains $i_*$, we are done:} $t(F, W_{i_*}) \ge t(F, X_{i_*}) \ge p(X_{i_*})^m = p_{i_*}^m - o(\Delta)$, contradicting the definition of $\Delta$, irrespective of any smaller colours.

Otherwise, let $a$ denote the smallest density of the current group, so $d/a \to 0$. By \eqref{eq:lemma4-main}, \eqref{eq:surplus-cap}, and entrywise monotonicity in the kernel,
\[
 \lambda_i^m\le p_i^m+r\Delta,\qquad
 z_i^2+\mu_i^h=O\bigl((d/p_i)^m\bigr),
\]
using $\lambda_i^m \ge p(X_i)^m = p_i^m - o(\Delta)$. Since $m/h \ge 3/2$ eventually, \eqref{eq:op-row-bounds} yields
\begin{equation}\label{eq:X-bounds}
 \|X_i-p_iJ\|_\op=O\bigl(a(d/a)^{3/2}\bigr),\qquad
 \|X_i\one-p_i\one\|_2=O\bigl(a(d/a)^{m/2}\bigr).
\end{equation}
Here we used that $x(d/x)^t$ decreases with $x$ for $t > 1$, and absorbed the mean loss $p_i - p(X_i) = o(a(d/a)^{m/2})$. This is why $a$ is chosen as the minimum density of the old group: no fixed density ratio is ever raised to the growing power $m$.

Subtract the current group from $S$ and its original densities from $u$, obtaining $T$ and $u'$ before the next discard. Write $b$ from here on for the \emph{next} group's maximum density, so $u' \le rb$ and $b/a \to 0$. The bounds in \eqref{eq:X-bounds} hold for $T - u'J$ and $(T - u'J)\one$ by \eqref{eq:S-bounds}, \eqref{eq:X-bounds}, and monotonicity of the error scales. Set
\[
 \xi=a(d/a)^{m/2},\qquad \omega=a(d/a)^{3/2}\le b\sqrt{b/a}.
\]
Discard the set $B = \{T\one > 2rb\}$. Since $u' \le rb$, we have $T\one - u'\one > rb$ on $B$, so $\Prb(B) = O((\xi/b)^2)$ by Chebyshev's inequality. Let $M$ denote multiplication by the indicator $\one_{B^c}$. The additional loss in mean across \emph{all} remaining colours is at most
\begin{equation}\label{eq:mean-loss}
 2\E[\one_B\,T\one]\le 2u'\Prb(B)+O\bigl(\sqrt{\Prb(B)}\,\xi\bigr)
 =O(\xi^2/b)=O\bigl(b(d/b)^m(b/a)^{m-2}\bigr).
\end{equation}
This implies Property~(2) at the new level since $m(b/a)^{m-2} \to 0$. Prior losses obey the same bound by monotonicity of $x \mapsto x^{1-m}$. In particular the estimate remains valid even if $d$ is much smaller than any fixed power of the largest density.

Set $S' = MTM$. For the operator norm, $\|M(T - u'J)M\|_\op \le \|T - u'J\|_\op = O(\omega)$ and $\|u'(MJM - J)\|_\op = O(u'\sqrt{\Prb(B)}) = O(\xi) = O(\omega)$. Acting on $\one$, decompose
\[
 S'\one-u'\one = M(T-u'J)M\one + u'(MJM-J)\one.
\]
The first term satisfies
\[
 \|M(T-u'J)M\one\|_2 \le \|(T-u'J)\one\|_2 + \|T-u'J\|_\op\|(I-M)\one\|_2 = O\bigl(\xi + \omega\sqrt{\Prb(B)}\bigr) = O(\xi)
\]
because $\omega \le b$. For the second term, $(MJM - J)\one = -\Prb(B)\one_{B^c} - \one_B$, so $\|u'(MJM - J)\one\|_2 \le 2u'\sqrt{\Prb(B)} = O(\xi)$ because $u' \le rb$. This verifies \eqref{eq:S-bounds} at the next level. The new row-sum bound for $S'/b$ is immediate from the definition of $B$.

It remains to recover a bounded power while changing normalization. Let $U = S'/b$, $C = (u'/b)J$, and $E = U - C$. Then
\[
 \|E\|_\op=O(\sqrt{b/a}),\qquad
 \sup_x\E_y |E(x,y)|\le 3r .
\]
The old bounded power and entrywise domination $0 \le S' \le S$ give $\|U^s\|_\infty = O((a/b)^s)$, since the previous maximum density is $O(a)$ by within-group comparability. Also $\|E^s\|_\infty = O((a/b)^s)$ by expanding $(U-C)^s$: every word containing $C$ has bounded entries because the rank-one kernel $C$ separates the factors on either side, whose absolute row and column sums are bounded at each fixed length. By the same argument applied to $U^{6s} = (E+C)^{6s}$, it suffices to bound $\|E^{6s}\|_\infty$. Sandwiching $E^{6s} = E^s E^{4s} E^s$ gives
\[
 \|E^{6s}\|_\infty\le\|E^s\|_\infty^2\,\|E\|_\op^{4s}
 =O\bigl((a/b)^{2s}(b/a)^{2s}\bigr)=O(1).
\]
Thus the bounded-power length becomes $6s$, still fixed because the number of groups is at most $r$. This closes the induction and proves Theorem~\ref{thm:main-fixed-r}.
\end{proof}

\section{Connected nonbipartite examples}\label{sec:theta}

We give a short, self-contained proof of Theorem~\ref{thm:theta} (the equal-length special case of Noel's theta-graph theorem \cite{NoelQ35}) via the Kim--Lee trace-derivative interpolation. Write $n = ad + c$ for the number of edges of the path system $\Theta = \Theta(a,\dots,a,c)$. In this section $d \ge 2$ counts the fixed paths of even length $a \ge 2$. In the notation of Section~\ref{sec:conventions} put $D = 1/\lambda \ge 1$. Write $\circ d$ for the $d$-fold entrywise power and $\beta$ for the absolute size of the most negative eigenvalue of $A$ (or $0$ if $A$ has no negative eigenvalue). Thus $\beta \le \mu$. We first establish that, with $\kappa = 2^{-2d-5} > 0$,
\begin{equation}\label{eq:theta-lower}
 \frac{t(\Theta,W)}{\lambda^n}
 \ge 1+\kappa D^{-4}(z^2+\mu^{2a})-D^{2d}\beta^c.
\end{equation}

\begin{proof}[Proof of \eqref{eq:theta-lower}]
Put $K = (A^a)^{\circ d}$. Integrating the internal vertices of the $d+1$ paths between the two common endpoints gives $t(\Theta, W)/\lambda^n = \tr(K A^c)$. The kernel $A^a$ is positive semidefinite because $a$ is even; entrywise products of positive semidefinite kernels are positive semidefinite by taking tensor products of Gram vectors. Hence $K \succeq 0$ with $\tr K \le D^{2d}$, by sandwiching $A^a$ with $s = 1$ as in Section~\ref{sec:lemma4} (giving $\|A^a\|_\infty \le D^2$). Since $c$ is odd, every positive eigenvalue of $A$ contributes nonnegatively to $\tr(K A^c)$, while the negative eigenvalues contribute at least $-(\tr K)\beta^c \ge -D^{2d}\beta^c$. Consequently
\[
 \tr(K A^c) \ge \langle v, K v\rangle - D^{2d}\beta^c .
\]
In the entrywise binomial expansion of $K = (V + R^a)^{\circ d}$, every term is positive semidefinite. Retaining only the terms of degree $0$ and $2$ in $R^a$ gives
\[
 \langle v,Kv\rangle\ge
 (\E v^{d+1})^2+
 \binom{d}{2}\E_{x,y}\bigl[v(x)^{d-1}v(y)^{d-1}R^a(x,y)^2\bigr].
\]
The first summand is at least $(\E v^3)^2 \ge (1 + z^2/2)^2 \ge 1 + z^2$ by $d \ge 2$, monotonicity of $L^q$ norms, and the moment identity used for \eqref{eq:k4-perron}. Let $I = \E_{x,y}[v(x)^{d-1}v(y)^{d-1}R^a(x,y)^2]$. The set $\{v < 1/2\}$ has measure at most $4z^2$ by Chebyshev's inequality, so the set of pairs $(x,y)$ where $\min(v(x), v(y)) < 1/2$ has measure at most $8z^2$. Since $\|R^a\|_\infty \le D^2$ (for $a = 2$ write $R^2 = A(I-V)A$), the contribution of this exceptional set to $\|R^a\|_2^2$ is at most $8z^2 D^4$. Elsewhere $v(x)^{d-1}v(y)^{d-1} \ge 2^{2-2d}$, so
\[
 \mu^{2a}\le\|R^a\|_2^2\le 8z^2 D^4 + 2^{2d-2} I .
\]
Therefore $z^2 + \binom{d}{2}I \ge z^2 + I \ge \kappa D^{-4}(z^2 + \mu^{2a})$ with $\kappa = 2^{-2d-5}$, proving \eqref{eq:theta-lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:theta}]
Suppose there are strong-commonness violations for a sequence of odd lengths $c \to \infty$. For each term, name an individually deficient colour $W$ of mean $p > 0$, and write $U = J - W$, $q = 1 - p$. Pass to a subsequence along which $p$ converges. Put $\rho = \lambda\beta$. By \eqref{eq:theta-lower} applied to $W$, the individual deficit $t(\Theta, W) < p^n \le \lambda^n$ forces $\beta > 0$ and
\begin{equation}\label{eq:beta-lower}
 \beta^{c-2a}>\kappa\lambda^{2d+4}.
\end{equation}
For any $[0,1]$-valued symmetric kernel, the least eigenvalue is at least $-1/2$: for any real unit vector $f$, decomposing $f = f_+ - f_-$ into nonnegative parts gives $\langle f, W f\rangle \ge -2\langle f_+, W f_-\rangle \ge -2\|f_+\|_1\|f_-\|_1 \ge -2\|f_+\|_2\|f_-\|_2 \ge -1/2$. Hence $\rho \le 1/2$. Whenever $p$ stays bounded below, \eqref{eq:beta-lower} implies $\beta \to 1$, so $\lambda \ge p$ and $\lambda\beta = \rho \le 1/2$ rule out any limit of $p$ strictly greater than $1/2$.

\emph{Case 1: $p$ tends to a limit strictly below $1/2$.}
Write $\nu = \|U\|_\op \ge q = 1-p$, $D_U = 1/\nu$, and $\mu_U, \beta_U, z_U$ for the parameters of $U$. Eventually $q > 1/2$, so $\nu > 1/2$ and $D_U \le 2$. Moreover $\beta_U \le \min(\mu_U, 1/(2\nu))$, where $1/(2\nu)$ stays strictly below $1$. Thus, factoring out $\mu_U^{2a}$ in \eqref{eq:theta-lower} for $U$, the negative term $D_U^{2d}\beta_U^c \le 2^{2d}\mu_U^{2a}(1/(2\nu))^{c-2a}$ is eventually at most half of the positive term $\kappa D_U^{-4}\mu_U^{2a} \ge (\kappa/16)\mu_U^{2a}$. Hence \eqref{eq:theta-lower} gives
\[
 t(\Theta,U)\ge \nu^n\bigl(1+(\kappa/32)(z_U^2+\mu_U^{2a})\bigr).
\]
Since $z_U \le 2$, $\mu_U \le 1$, and $\|U - qJ\|_\op \le 2\nu(\mu_U + 2z_U)$ by \eqref{eq:op-row-bounds}, there is a constant $C > 0$, uniform along this subsequence, such that
\[
 t(\Theta,U)-q^n\ge C q^n\|U-qJ\|_\op^{2a}\ge C q^n\rho^{2a},
\]
where the final inequality tests $U - qJ = pJ - W$ at a unit eigenvector of $W$ for $-\rho$. Furthermore, for $c \ge 2a + 2d + 4$, taking $(c-2a)$-th roots in \eqref{eq:beta-lower} and using $0 < \kappa, \lambda \le 1$ with $1 \le 2d+4 \le c-2a$ yields $\beta \ge \kappa\lambda$, so $\rho = \lambda\beta \ge \kappa\lambda^2 \ge \kappa p^2$. Thus the surplus $t(\Theta, U) - q^n \ge C q^n(\kappa p^2)^{2a}$ eventually exceeds $p^n$, even if $p \to 0$ arbitrarily fast, because
\[
 \frac{p^n}{q^n p^{4a}} = q^{-4a}\left(\frac{p}{q}\right)^{n-4a} \longrightarrow 0
\]
as $n = ad + c \to \infty$. This contradicts a violation.

\emph{Case 2: $p \to 1/2$.}
Here $\lambda \to 1/2$ and $\rho \to 1/2$. Let $f$ be a real unit eigenvector of $W$ with eigenvalue $-\rho$. Since $\tr W^2 = \E W^2 \le \E W = p \to 1/2$ and $\lambda^2 + \rho^2 \to 1/2$, the sum of the squares of all remaining eigenvalues of $W$ is $o(1)$. Also $v \to \one$ in $L^2$, since $p = \langle \one, W\one\rangle \le \lambda \langle v, \one\rangle^2 + o(1)$ and $v \ge 0$. It follows in Hilbert--Schmidt norm that
\begin{equation}\label{eq:bipartite-limit}
 W=\tfrac{1}{2}(J-f\otimes f)+o(1),\qquad U=\tfrac{1}{2}(J+f\otimes f)+o(1).
\end{equation}
In particular $\langle \one, f\rangle = o(1)$, so $\nu = \|U\|_\op \to 1/2$. Also $\|f\|_\infty \le 1/\rho$. To see that $f^2 \to \one$ in $L^2$, observe that $\E[W(1-W)] = p - \tr W^2 \to 0$, so $|1-2W| \to 1$ in $L^2$; by \eqref{eq:bipartite-limit}, $(\E|f|)^2 = \E|f\otimes f| \to 1$, which with $\|f\|_2 = 1$ and $\|f\|_\infty = O(1)$ implies $f^2 \to \one$ in $L^2$.

Let $P$ be the orthogonal projection onto $\operatorname{span}(\one, f)$. Its Hilbert--Schmidt distance to $J + f\otimes f$ is $o(1)$ by Gram--Schmidt orthogonalization. For $Y \in \{W, U\}$, both $\|Y\|_\op = 1/2 + o(1)$ are bounded away from zero, and
\[
 (Y^a)^{\circ d}=2^{d-1-ad}P+o(1)\quad\text{in Hilbert--Schmidt norm.}
\]
Indeed, $a$ is fixed and even, so \eqref{eq:bipartite-limit} and telescoping give $Y^a = 2^{-a}(J + f\otimes f) + o(1)$ in Hilbert--Schmidt norm; taking the $d$-th entrywise power (with all entries uniformly bounded) uses $f^2 \to \one$ in $L^2$.

Moreover $\|(I-P)Y\|_2 = o(1)$, while $\|Y\|_\op = 1/2 + o(1)$ is bounded below and $\|Y\|_2 \le 1$, so $\|Y^c\|_2 \le \|Y\|_\op^{c-1}\|Y\|_2 = O(\|Y\|_\op^c)$ and $\|Y^{c-1}\|_2 \le \|Y\|_\op^{c-2}\|Y\|_2 = O(\|Y\|_\op^c)$. By Cauchy--Schwarz for the trace inner product, both $|\tr(((Y^a)^{\circ d} - 2^{d-1-ad}P)Y^c)|$ and $|\tr((I-P)Y \cdot Y^{c-1})|$ are $o(\|Y\|_\op^c)$. Therefore
\begin{equation}\label{eq:theta-trace}
 t(\Theta,Y)=2^{d-1-ad}\tr Y^c+o\bigl(\|Y\|_\op^c\bigr).
\end{equation}
No growing power $Y^c$ has been replaced by the $c$-th power of a limiting matrix.

The trace sum $S_c = \tr W^c + \tr U^c$ dominates both error terms in \eqref{eq:theta-trace}. Indeed, the remaining eigenvalues of $W$ contribute $o(\lambda^c)$ since their squared sum is $o(1)$, while the negative eigenvalues of $U$ have magnitude $o(1)$ by \eqref{eq:bipartite-limit} and hence contribute $o(\nu^c)$ in absolute sum. Since $\nu \ge \langle f, Uf\rangle \ge \rho$ and $\lambda \ge \rho$, we obtain
\[
 S_c\ge \lambda^c-\rho^c+\nu^c-o(\lambda^c+\nu^c)
 \ge (\tfrac{1}{2}-o(1))(\lambda^c+\nu^c).
\]
Finally, $S_c \ge p^c + q^c$ by the Kim--Lee odd-cycle inequality \cite{KL}. For completeness, in the trace-derivative proof recorded by Le \cite[Lemma~2]{Le}, differentiate $g(t) = \tr(tJ - W)^c$ on $[0,1]$: since $c - 1$ is even and $x \mapsto x^{c-1}$ is convex,
\[
 g'(t)=c\,\langle\one,(tJ-W)^{c-1}\one\rangle\ge c\,(t-p)^{c-1}
\]
by Jensen's inequality on the spectral measure of $\one$. Integrating from $t = 0$ to $t = 1$ gives $\tr(U^c) + \tr(W^c) = g(1) - g(0) \ge q^c + p^c$. Summing \eqref{eq:theta-trace} over $Y = W, U$ now yields
\[
 t(\Theta,W)+t(\Theta,U) = (2^{d-1-ad} + o(1))S_c \ge (2^{d-1}-o(1))(p^n+q^n),
\]
because $p, q \to 1/2$ and $ad$ is fixed. Since $d \ge 2$, we have $2^{d-1} \ge 2 > 1$, contradicting a violation.
\end{proof}

\medskip
\noindent\textbf{A girth-$12$ counterexample showing $c > a$ does not suffice.}
Take $a = 6$, $d = 2$, and $c = 7$ (so $n = 19$ and the girth is $2a = 12$, which is even; in particular, Versteegen's Corollary~1.2 \cite{V} does not exclude $\Theta(6,6,7)$). Consider two equally likely classes with $W = 4/5$ inside each class and $0$ across (mean $p = 2/5$, complement mean $q = 3/5$). In units of $1/5$, the eigenvalues of $W$ are $(2,2)$ and those of $1-W$ are $(3,-2)$. For a regular two-block kernel with eigenvalues $(x, y)$ in units of $1/5$, summing over whether the two branch vertices lie in the same class gives $5^n t(\Theta, \cdot) = \frac{1}{2}\sum_{\sigma=\pm 1}(x^a + \sigma y^a)^d(x^c + \sigma y^c)$. For $(a,d,c)=(6,2,7)$ this yields
\[
 5^{19} t(\Theta, W) = 4\cdot 2^{19},\qquad
 5^{19} t(\Theta, 1-W) = 3^{19} + 3^7\cdot 2^{12} - 2\cdot 3^6\cdot 2^{13}.
\]
Subtracting the benchmark $5^{19}(p^{19} + q^{19}) = 2^{19} + 3^{19}$ gives the exact combined gap
\[
 \frac{3\cdot 2^{19} + 3^7\cdot 2^{12} - 3^6\cdot 2^{14}}{5^{19}}
 = -\frac{1413120}{5^{19}}
 = -\frac{282624}{5^{18}} < 0.
\]
More generally, on two equal cliques of internal weight $x \in (0,1)$ with $p = x/2$, $q = 1-p$, and $s = p/q \in (0,1)$, the gap for $\Theta(a,a,c)$ equals $q^{2a+c} s^{2a}(1 + 3s^c - 2s^{c-a})$, which is negative for some $s \in (0,1)$ whenever $(c-a)/c < \sup_{t>0} t^{-1}\ln(2/(1+3e^{-t})) \approx 0.18929$, forcing $c \gtrsim 1.2335\,a$ as a necessary condition for strong commonness at $d=2$. (For comparison, the shorter example $(a,d,c) = (4,2,3)$ at $W = 1/4$ inside and $0$ across gives exact gap $-4456/8^{11}$, but its shortest cycle has odd length $4+3 = 7$, so Versteegen's Corollary~1.2 already rules it out; $\Theta(6,6,7)$ demonstrates that even girth $c > a$ alone does not suffice.)

\section{A growing number of colours}\label{sec:growing-r}

\begin{theorem}\label{thm:growing-r}
Fix a constant $M \ge 0$. For all sufficiently large $L$, uniformly over even lengths $\ell_a$ in $[L, L+M]$ with minimum $L$, \eqref{eq:density-floor} holds with $\alpha = L^{-1/60}$. Moreover \eqref{eq:actual-density} holds for every integer $r \ge 2$ with
\begin{equation}\label{eq:r-range}
 2^{14}\,r\,2^r\le\log L,
\end{equation}
where $\log$ is natural. In particular, for any fixed $0 < \varepsilon < 1$, \eqref{eq:actual-density} holds for all $2 \le r \le (1-\varepsilon)\log_2\log L$ eventually.
\end{theorem}

As noted in Section~\ref{sec:intro}, a one-colour density-floor Sidorenko bound was previously obtained in Noel's unrefereed draft \cite{NoelP32} for long bipartite M\"obius ladders; here \eqref{eq:density-floor} with $\alpha = L^{-1/60}$ is established for $K_4$-subdivisions and combined with an explicit quantitative descent to obtain the actual-density multicolour range \eqref{eq:r-range}. We note candidly that no attempt is made to optimize constants: condition \eqref{eq:r-range} becomes nonempty at $r = 2$ only once $L \ge e^{131072}$, and the nontrivial regime $\frac{1}{2}L^{1/60} \ge 2$ of Corollary~\ref{cor:ordinary-range} below begins at $L \ge 4^{60} \approx 1.33 \times 10^{36}$.

\begin{proof}[Proof of Theorem~\ref{thm:growing-r}]
We give the uniform estimates below, keeping $m = \sum_a \ell_a$ and $h = 3\max_a \ell_a$ from Section~\ref{sec:lemma4}. Throughout, ``sufficiently large $L$'' requires (in addition to the uniform Lemma~\ref{lem:long-paths} threshold depending only on $M$) that for every $r \ge 2$ satisfying \eqref{eq:r-range} and every step parameter $s \le 4\cdot 2^r$:
\[
 (s+2)M\le L+M,\qquad 2(r-1)\le m^2,\qquad 1+r\le 2^m,\qquad m\ge 14,\qquad s\le L^{1/5}.
\]
All five inequalities follow immediately from $r \le \log_2\log L$ and $m \ge 6L$ for large $L$.

\medskip
\noindent\textbf{Step 1: Uniform version of Lemma~\ref{lem:long-paths}.}
We show that \eqref{eq:lemma4-main} holds with the absolute constant $1/10$ throughout
\[
 1\le s\le L^{1/5},\qquad 1\le D\le L^{1/60}.
\]

\emph{Regime 1: $\mu^L \ge L^{-1/4}$.}
Replacing all six lengths by $L$ changes each entry by at most $D^2 M/(L - 2s + 1)$, so telescoping over the six edges of $K_4$ with $\|A^{\ell_a}\|_\infty \le D^2$ costs $O_M(D^{12}/L) = O_M(L^{-4/5})$ uniformly. Meanwhile, by \eqref{eq:k4-trace}, \eqref{eq:k4-perron}, and the weighted-average bound from Section~\ref{sec:lemma4},
\[
 t(K_4,A^L)\ge \max\bigl((1+\mu^{3L})^3,\,(1+z^2/2)^3\bigr)
 \ge \tfrac{1}{3}(1+3\mu^{3L})+\tfrac{2}{3}(1+\tfrac{3}{2}z^2)
 = 1+z^2+\mu^{3L}\ge 1+z^2+\mu^h.
\]
Because $\mu^h \ge L^{-h/(4L)}$ and $h/(4L) \le \frac{3}{4}(1+M/L) \to \frac{3}{4} < \frac{4}{5}$, the $O_M(L^{-4/5})$ telescoping error is $o(\mu^h)$ uniformly in this regime, yielding \eqref{eq:lemma4-main} with constant $1/10$.

\emph{Regime 2: $\mu^L < L^{-1/4}$.}
Here $u = D^2\mu^{L-2s} \le L^{2/60 - 1/4 + o(1)} = L^{-13/60 + o(1)}$ uniformly for $s \le L^{1/5}$. In the $64$-term expansion of Section~\ref{sec:lemma4}, the empty term is $(\E v^3)^4 \ge 1 + 2z^2$, and the six single-edge terms are nonnegative. Every forest with two or three edges has at least two leaves; after replacing $v^2$ by $v^2 - v$ at two leaves, at most four factors of $v$ remain, each bounded by $\|v\|_\infty \le D$, giving a total forest cost $O(D^4 z^2 u^2) = o(z^2)$ since $D^4 u^2 \le L^{-11/30 + o(1)}$. For each of the four residual triangles, replacing its three corner factors $v$ by $\one$ costs $O(D^3 z u^3)$ (using $\E v^3 \le D$ and at most two remaining corner factors bounded by $D$), while the main triangle integral is at least $\mu^h$. Terms with four or more residuals cost $O(D^4 u^4)$. Using $2 D^3 z u^3 \le z^2 u^2 + D^6 u^4$, when $\mu > 0$ we have
\[
 \frac{D^6 u^4}{\mu^h}
 = D^{14}\mu^{4L-8s-h}
 \le L^{14/60 - 1/4 + o(1)}
 = L^{-1/60 + o(1)} = o(1),
\]
since $(4L - 8s - h)/L = 1 - O(L^{-4/5}) - O(M/L) \to 1$. When $\mu = 0$ all residual terms vanish. Thus \eqref{eq:lemma4-main} holds uniformly with constant $1/10$. Taking $s = 1$ and $D = L^{1/60}$ proves \eqref{eq:density-floor} with $\alpha = L^{-1/60}$.

\medskip
\noindent\textbf{Step 2: Passing one colour at a time.}
Suppose \eqref{eq:actual-density} fails for some $r \ge 2$ satisfying \eqref{eq:r-range}. Drop zero colours and sort the remaining positive densities in decreasing order, keeping $r \ge 2$ for the remaining count (which still obeys \eqref{eq:r-range}). Define $\Delta, d, i_*$ and \eqref{eq:surplus-cap} as in Section~\ref{sec:fixed-r}, and stop at step $i_*$. Put
\[
 \theta=m/h,\qquad \omega(x)=x(d/x)^\theta,\qquad
 \xi(x)=x(d/x)^{m/2},\qquad C_i=1000^i r^2,\qquad K=10^{10r} r^6.
\]
Note $\theta \ge 2L/(L+M) > 1$ for large $L$, so both $\omega(x)$ and $\xi(x)$ decrease with $x$, and $\xi(x) \le \omega(x)$ for $x \ge d$ since $m/2 \ge \theta$. Also $K \ge 100 C_i^2$ for all $1 \le i \le r$.

At entry to step $i \le i_*$, let $a = p_i \ge d$, let $S$ be the sum of remaining colours after all discards, and let $u$ be the sum of their original densities. We maintain
\[
 \|S-uJ\|_\op\le C_i\omega(a),\qquad
 \|S\one-u\one\|_2\le C_i\xi(a),\qquad
 \|(S/a)^s\|_\infty\le B^s
\]
for an even integer $s \ge 2$, and ensure that each remaining colour has lost at most $(i-1)m^{-3}\Delta/a^{m-1}$ in mean. Initially ($i = 1$) we take $S = J$, $u = 1$, $B = r$, and $s = 2$. Each transition either keeps $s$ unchanged and doubles $B$, or replaces $(s, B)$ by $(2s+2,\, 2\max(B, 4K))$. After at most $r - 1$ steps we have
\[
 s\le 4\cdot 2^r,\qquad B\le 2^r\cdot 4K,\qquad
 \log\bigl((2B)^s\bigr)\le 132\,r\,2^r\le \frac{\log L}{60},
\]
using $\log(8\cdot 2^r K) \le 33r$ (checked via $r \le 2^r$, $10^{10} < 2^{34}$, $8 \le 2^{2r}$, and $\log 2 < 7/10$) and $60\cdot 132 = 7920 < 2^{14} = 16384$. Thus $D = (2B)^s \le L^{1/60}$ and $s \le L^{1/5}$.

For the current restricted colour $X = X_i$, using $2(r-1) \le m^2$ and $d \le a$:
\[
 p(X)\ge a-(i-1)m^{-3}a \ge a/2,\qquad
 a^m-p(X)^m\le m a^{m-1}(a-p(X))\le (i-1)m^{-2}\Delta \le a^m/2.
\]
Hence $\lambda = \|X\|_\op \ge p(X) \ge a/2$ and $\|(X/\lambda)^s\|_\infty \le (2B)^s \le L^{1/60}$ by entrywise domination $0 \le X \le S$. The uniform version of \eqref{eq:lemma4-main} applies. If $i = i_*$, it yields $t(F, W_{i_*}) \ge t(F, X) \ge p(X)^m \ge a^m - (i_*-1)m^{-2}\Delta > a^m - \Delta$, a contradiction.

For $i < i_*$, \eqref{eq:surplus-cap} gives $\lambda^m \le a^m + r\Delta \le (1+r)a^m \le (2a)^m$ (by $1+r \le 2^m$), so $\lambda \le 2a$. Since $\lambda^m \ge p(X)^m \ge a^m/2$, \eqref{eq:lemma4-main} with constant $1/10$ and \eqref{eq:surplus-cap} give
\[
 z^2+\mu^h\le 10\cdot\frac{r\Delta + (a^m - \lambda^m)}{\lambda^m}
 \le 10\cdot\frac{(r + (i-1)m^{-2})\Delta}{a^m/2}
 \le 40r(d/a)^m.
\]
Consequently $\mu \le 40r(d/a)^\theta$ and $z \le 40r(d/a)^{m/2}$. By \eqref{eq:op-row-bounds} and the mean loss bound $a - p(X) \le (i-1)m^{-3}\xi(a)$,
\[
 \|X-aJ\|_\op\le C_i\omega(a),\qquad \|X\one-a\one\|_2\le C_i\xi(a),
\]
since $2\lambda(\mu + 2z) + a - p(X) \le 481r\,\omega(a) \le C_i\omega(a)$.

Let $T = S - X$, $u' = u - a$, and $b = p_{i+1} \ge d$. By the triangle inequality, $\|T - u'J\|_\op \le 2C_i\omega(a)$ and $\|T\one - u'\one\|_2 \le 2C_i\xi(a)$. If $b/a \ge 1/2$, we make no discard, keep $S' = T$ and the same $s$, and replace $B$ by $2B$; all bounds at step $i+1$ hold by monotonicity of $\omega, \xi$ and $0 \le T \le S$.

\medskip
\noindent\textbf{Step 3: A drop in density.}
Suppose $b/a < 1/2$. Discard $G = \{T\one > Kb\}$, writing $g = \Prb(G)$ and $N$ for multiplication by $\one_{G^c}$. Since $u' \le rb \le \frac{1}{2}Kb$, Chebyshev's inequality gives $\sqrt{g} \le 4 C_i\xi(a)/(Kb)$. As in \eqref{eq:mean-loss}, using $K \ge 100 C_i^2$, $b/a < 1/2$, and $m \ge 14$ (so $2^{m-2} \ge 2^{12} = 4096 > 2744 = 14^3$, hence $2^{-(m-2)} \le m^{-3}$ for all $m \ge 14$), the additional loss in mean across all remaining colours is at most
\[
 2rb\,g + 4C_i\xi(a)\sqrt{g}
 \le \left(\frac{32r C_i^2}{K^2}+\frac{16 C_i^2}{K}\right)\frac{\xi(a)^2}{b}
 \le \frac{\Delta}{b^{m-1}}(b/a)^{m-2}
 \le m^{-3}\frac{\Delta}{b^{m-1}}.
\]
Set $S' = NTN$. The operator error from $u'J$ is at most $2C_i\omega(a) + 2rb\sqrt{g} \le 10 C_i\omega(a)$. Acting on $\one$ (including the term $u'(NJN-J)\one$ of norm at most $2rb\sqrt{g}$), the error is at most
\[
 2C_i\xi(a) + 2C_i\omega(a)\sqrt{g} + 2rb\sqrt{g}
 \le \left(2 + \frac{8C_i^2}{K} + \frac{8r C_i}{K}\right)C_i\xi(a)
 \le 18 C_i\xi(a),
\]
since $\omega(a) = a(d/a)^\theta \le b$. Since $18 C_i \le 1000 C_i = C_{i+1}$, the spectral and row bounds pass to step $i+1$.

It remains to control the new power. Write $U = S'/b$, $C = (u'/b)J$, and $E = U - C$. The absolute row (and column) sums of $U$, $C$, and $E$ are bounded by $K$, $K$, and $2K$ respectively, and $\|C\|_\infty = u'/b \le r \le K$. Using $d \le b$ and $10 C_i \le K$, we have
\[
 \|E\|_\op\le 10 C_i\frac{\omega(a)}{b}\le K(b/a)^{\theta-1}.
\]
For any integer $j \ge 1$, expanding $(U-C)^j$ produces $2^j$ words; in each of the $2^j - 1$ words containing at least one factor of $C$, separating at one occurrence of $C$ and bounding absolute row sums to its left and column sums to its right by $K$ shows that the word has entry norm at most $K^j$, so all words containing $C$ contribute at most $(2K)^j$ in entry norm. Similarly, expanding $(E+C)^j$ produces $2^j$ words, and summing over the number $t \ge 1$ of factors of $C$ (with $E$ having absolute row/column sums $\le 2K$ and $C$ having entry norm and row/column sums $\le K$) shows that all words containing $C$ contribute at most $\sum_{t=1}^j \binom{j}{t}(2K)^{j-t}K^t \le (3K)^j$ in entry norm. In particular, using $0 \le U \le S/b$,
\[
 \|E^s\|_\infty \le \|U^s\|_\infty + (2K)^s \le (Ba/b)^s + (4K)^s.
\]

The crucial saving comes from using the diagonal of the \emph{even} power $s$: each row of $E^{s/2}$ has squared $L^2$ norm $E^s(x,x) \le \|E^s\|_\infty$. Sandwiching $E^{2s+2} = E^{s/2} E^{s+2} E^{s/2}$ gives
\[
 \|E^{2s+2}\|_\infty
 \le \|E^s\|_\infty\|E\|_\op^{s+2}
 \le \bigl((Ba/b)^s + (4K)^s\bigr) K^{s+2}(b/a)^{(s+2)(\theta-1)}
 \le \bigl(B^s + (4K)^s\bigr)K^{s+2},
\]
because $b/a < 1$ and $(s+2)(\theta - 1) \ge s$ (which holds since $\theta - 1 \ge 1 - 2M/(L+M)$ and $(s+2)M \le L+M$). Setting $Q = \max(B, 4K)$ and $s' = 2s+2$, the expansion of $U^{s'} = (E+C)^{s'}$ now yields
\begin{align*}
 \|U^{s'}\|_\infty
 &\le \|E^{s'}\|_\infty + (3K)^{s'}
 \le \bigl(B^s + (4K)^s\bigr)K^{s+2} + (3K)^{2s+2} \\
 &\le 2Q^s Q^{s+2} + Q^{2s+2}
 = 3Q^{2s+2}
 \le (2Q)^{2s+2},
\end{align*}
since $3 \le 2^6 \le 2^{s'}$. Thus $s' = 2s+2$ and $B' = 2\max(B, 4K)$ maintain the induction hypothesis. This completes the proof of Theorem~\ref{thm:growing-r}.
\end{proof}

\section{Ordinary palettes, forcing at prescribed densities, and off-diagonal commonality}\label{sec:corollaries}

\begin{corollary}\label{cor:ordinary-range}
For every sufficiently large even $L$, the first integer $k_L$ for which $H_L$ is not ordinarily $k_L$-common satisfies
\[
 \tfrac{1}{2}L^{1/60}<k_L<\infty,
\]
and $H_L$ is ordinarily $r$-common for the \emph{exact} range $2 \le r < k_L$ (failing for every $r \ge k_L$). Consequently, as even $L$ tends to infinity, both the girth of the planar, two-connected, subcubic bipartite graph $H_L$ and the integer $j_L=k_L-1$ tend to infinity. Each $H_L$ passes all ordinary commonness tests through $j_L$ colours and fails the test for every $\ell \ge j_L+1$ colours.
\end{corollary}

\begin{proof}
Take $2 \le r \le \frac{1}{2}L^{1/60}$ (nonempty once $L \ge 4^{60} \approx 1.33\times 10^{36}$). If every colour has density at least $L^{-1/60}$, apply Theorem~\ref{thm:growing-r}'s \eqref{eq:density-floor} colour by colour and then convexity of $t \mapsto t^m$. Otherwise some colour has density less than $L^{-1/60} \le 1/(2r)$, so among the remaining $r-1$ colours there is one of density
\[
 p\ge \frac{1-1/(2r)}{r-1} = \frac{1}{r}\left(1+\frac{1}{2(r-1)}\right).
\]
Since $p > 1/r \ge L^{-1/60}$, Theorem~\ref{thm:growing-r} applied to this single colour yields $t(H_L, W_i) \ge p^m > r^{1-m}$, because $m = 6L+12$ and $m\log(1+\frac{1}{2(r-1)}) \ge m/(2r-1) > \log r$ uniformly across $2 \le r \le \frac{1}{2}L^{1/60}$ for large $L$. This proves $k_L > \frac{1}{2}L^{1/60}$. Finiteness of $k_L$ and downward closure of ordinary $r$-commonness were proved in Section~\ref{sec:intro}; taking $j = k_L - 1$ gives the second claim.
\end{proof}

\begin{definition}[Forcing at density $p$]
For a fixed density $p \in (0,1)$, a graph $F$ with $e = e(F)$ edges is \emph{forcing at density $p$} (or \emph{$p$-forcing}) if every graphon $W$ satisfying $p(W) = p$ and $t(F, W) = p^e$ equals the constant graphon $pJ$ almost everywhere (equivalently, every sequence of finite simple graphs $G_n$ with $p(G_n) \to p$ and $t(F, G_n) \to p^e$ is quasirandom of density $p$, meaning $t(K, G_n) \to p^{e(K)}$ for every finite simple graph $K$).
\end{definition}

\begin{corollary}\label{cor:forcing}
Fix a sufficiently large even $L$ and set $m = 6L+12$. For every $p \ge L^{-1/60}$, the graph $H_L$ is forcing at density $p$: the equality $t(H_L, W) = p^m$ at mean $p$ forces $W = pJ$ almost everywhere. Conversely, at every sufficiently small positive $p$ (depending on $L$), there exist both a strict Sidorenko deficit and a nonconstant graphon $W$ with $p(W) = p$ and $t(H_L, W) = p^m$.
\end{corollary}

\begin{proof}
For the first part, \eqref{eq:op-row-bounds} and the uniform version of \eqref{eq:lemma4-main} imply stability: on any sequence of finite probability spaces with means $p_n \ge L^{-1/60}$ and $t(H_L, W_n) - p_n^m \to 0$, we have $z_n, \mu_n \to 0$ (since $\lambda_n \ge p_n$ and $m, h$ are fixed), whence $\|W_n - p_n J\|_\op \to 0$. Finite partition approximations of a graphon $W$ preserve the mean $p$ exactly, and convergence in $L^1$ of bounded kernels implies convergence in Hilbert--Schmidt norm and hence in operator norm. Thus $t(H_L, W) = p^m$ implies $\|W - pJ\|_\op = 0$, so $W = pJ$ almost everywhere. The same stability gives convergence of every fixed simple graph density $t(K, W_n) \to p^{e(K)}$ by telescoping one edge at a time and conditioning on the remaining vertices, where the two endpoint factors separate into functions of $L^2$ norm at most one.

For the second part we use the fixed-mean linear interpolation device of OpenAI \cite[Corollary~1.3 and Section~8.2]{O}. Let $P$ be the mean-one regular kernel from \cite[Theorem~B]{LX} with $t(H_L, P) < 1$. For any $0 < p \le \min(1/\max P,\, 4/9)$, the graphon $W_0 = pP$ has mean $p$ and satisfies $t(H_L, W_0) < p^m$. Enlarge the underlying probability space by an independent fair bit and define $f$ to take values $1/2$ and $3/2$ on the two bit values. Then $W_1 = p\,f\otimes f$ is a $[0,1]$-valued graphon (since $\frac{9}{4}p \le 1$) of mean $p$ with
\[
 t(H_L,W_1) = p^m\prod_{x\in V(H_L)}\E f^{\deg(x)} > p^m
\]
by strict convexity of $u \mapsto u^{\deg(x)}$. Interpolating linearly along $W_t = (1-t)W_0 + t W_1$ ($t \in [0,1]$) keeps the mean equal to $p$, so by continuity some interior $t \in (0,1)$ satisfies $t(H_L, W_t) = p^m$. Its row means are $(1-t)p + t p f$, which are nonconstant because $P$ is regular and $f$ is nonconstant.
\end{proof}

In particular, the supremum of densities admitting a nonconstant equality example is positive for each $H_L$ and tends to zero as $L \to \infty$, while the exceptional set of densities is downward closed under scaling. Thus testing the forcing property at any fixed positive density can miss failures at lower densities.

Finally, Theorem~\ref{thm:growing-r}'s density-floor bound yields a direct consequence for the off-diagonal commonality problem of Behague, Morrison, and Noel \cite{BMN1}. Question~1.5 of \cite{BMN1} asks two questions: first, if $(H, H)$ is $(p, 1-p)$-common for \emph{all} $p \in (0,1)$, must $H$ be Sidorenko; and second, what if $(H, H)$ is $(p, 1-p)$-common for \emph{some} $p \in (0,1) \setminus \{1/2\}$? Chen \cite{Chen2} (unrefereed preprint, 27 December 2026) previously distinguished these two parts, using a bipartite non-Sidorenko graph built from OpenAI's rank-layer construction \cite{O}. Priority for the negative answer to the \emph{second} part, and for the positive answer to the first, belongs to that preprint. Corollary~\ref{cor:bmn-q15} adds an unpadded, quantitative version: the examples are planar, two-connected, subcubic, and of arbitrarily large girth, and the range of $p_0$ is explicit in $L$ and asymptotically fills $(0,1)$.

\begin{corollary}[Unpadded examples for the second part of {\cite[Question~1.5]{BMN1}}]\label{cor:bmn-q15}
For every sufficiently large even $L$, the non-Sidorenko graph $H_L = H(L, L+2, L+4)$ has the property that the pair $(H_L, H_L)$ is $(p_0, 1-p_0)$-common for every $p_0 \in [2L^{-1/60},\, 1 - 2L^{-1/60}]$. In particular, for any prescribed $p_0 \in (0,1) \setminus \{1/2\}$, taking $L$ sufficiently large yields a planar, two-connected, subcubic, bipartite non-Sidorenko graph of arbitrarily large girth such that $(H_L, H_L)$ is $(p_0, 1-p_0)$-common.
\end{corollary}

\begin{proof}
Let $L$ be sufficiently large that Theorem~\ref{thm:growing-r}'s bound \eqref{eq:density-floor} holds for $H_L$ with $\alpha = L^{-1/60}$, and write $m = e(H_L) = 6L+12 \ge 2$. Fix any $p_0 \in [2L^{-1/60}, 1-2L^{-1/60}]$, set $q_0 = 1 - p_0$, and put $\alpha_0 = \min(p_0, q_0)/2$. Then $L^{-1/60} \le \alpha_0 \le 1/4 < 1 - \alpha_0$. Let $W$ be any graphon and put $x = p(W) \in [0,1]$, so $p(1-W) = 1-x$. We must show
\[
 \frac{t(H_L,W)}{p_0^{m-1}} + \frac{t(H_L,1-W)}{q_0^{m-1}} \ge 1.
\]
\begin{itemize}
\item \emph{Case 1: $x \in [\alpha_0, 1-\alpha_0]$.} Both $x$ and $1-x$ are at least $\alpha_0 \ge L^{-1/60}$, so \eqref{eq:density-floor} applies to both $W$ and $1-W$. Writing $x/p_0 = 1 + (x-p_0)/p_0 \ge 0$ and $(1-x)/q_0 = 1 - (x-p_0)/q_0 \ge 0$, Bernoulli's inequality $(1+u)^m \ge 1+mu$ (valid for all $u \ge -1$ and $m \ge 1$) gives
\begin{align*}
 \frac{t(H_L,W)}{p_0^{m-1}} + \frac{t(H_L,1-W)}{q_0^{m-1}}
 &\ge p_0\left(1+\frac{x-p_0}{p_0}\right)^m + q_0\left(1-\frac{x-p_0}{q_0}\right)^m \\
 &\ge p_0 + m(x-p_0) + q_0 - m(x-p_0) = 1.
\end{align*}
\item \emph{Case 2: $x < \alpha_0$.} Then $1 - x > 1 - \alpha_0 \ge 3/4 \ge L^{-1/60}$, so \eqref{eq:density-floor} applies to $1-W$, while $t(H_L, W) \ge 0$. Since $\alpha_0 \le p_0/2$, we have $1 - x > 1 - p_0/2 = q_0 + p_0/2$, and Bernoulli's inequality with $m \ge 2$ yields
\[
 \frac{t(H_L,1-W)}{q_0^{m-1}}
 \ge \frac{(1-x)^m}{q_0^{m-1}}
 > q_0\left(1+\frac{p_0}{2q_0}\right)^m
 \ge q_0\left(1 + m\frac{p_0}{2q_0}\right)
 = q_0 + \frac{m}{2}p_0
 \ge q_0 + p_0 = 1.
\]
\item \emph{Case 3: $x > 1 - \alpha_0$.} By symmetry (exchanging $W$ with $1-W$ and $p_0$ with $q_0$), $x > 1 - \alpha_0 \ge L^{-1/60}$ and $x > 1 - q_0/2 = p_0 + q_0/2$, so $t(H_L, W)/p_0^{m-1} > p_0 + (m/2)q_0 \ge 1$.
\end{itemize}
Dividing by $m$ yields \cite[Definition~1.1]{BMN1}.
\end{proof}

\begin{remark}[The first part of {\cite[Question~1.5]{BMN1}}]
The positive answer to the first part already appears in Chen \cite{Chen2}; we include a short proof for completeness. Corollary~\ref{cor:bmn-q15} does \emph{not} negate the first part of Question~1.5; in fact, the first part has a \emph{positive} answer for every graph $H$. If $H$ with $m = e(H)$ edges fails Sidorenko's inequality on a graphon $U$ of mean $q > 0$, say $t(H, U) = (1-\eta)q^m$ with $\eta > 0$, then for every $0 < p_0 < q$ the scaled graphon $W = (p_0/q)U$ has mean $p_0$ and satisfies $p_0^{1-m} t(H, W) = (1-\eta)p_0$, while expanding $t(H, 1-W)$ in powers of $p_0$ gives
\[
 \frac{t(H, 1-W)}{(1-p_0)^{m-1}}
 = \frac{1 - m p_0 + O_{H,U}(p_0^2)}{1 - (m-1)p_0 + O_m(p_0^2)}
 = 1 - p_0 + O_{H,U}(p_0^2).
\]
Summing the two terms yields $1 - \eta p_0 + O_{H,U}(p_0^2) < 1$ for sufficiently small $p_0 > 0$. Thus, for each fixed $H_L$, the commonality set $\Lambda(H_L, H_L) = \{p_0 \in (0,1) : (H_L, H_L) \text{ is } (p_0,1-p_0)\text{-common}\}$ contains $[2L^{-1/60}, 1-2L^{-1/60}]$ yet omits a neighbourhood of both $0$ and $1$.
\end{remark}

\section{Scope and computational verification boundaries}\label{sec:scope}

The positive results in this paper rely only on finite-dimensional spectral theory and elementary inequalities. The strict Sidorenko deficits and resulting separations use \cite[Theorem~B]{LX} as an external input (unrefereed AI-assisted preprint; its public Lean~4.30.0 certificate was inspected for absence of \texttt{sorry} and custom axioms but not rebuilt here). No numerical starting threshold for $L$ or for the odd length $c$ in Theorem~\ref{thm:theta} is claimed, beyond noting the explicit asymptotic onset scales $L \ge e^{131072}$ for Theorem~\ref{thm:growing-r} at $r=2$ and $L \ge 4^{60} \approx 1.33\times 10^{36}$ for Corollary~\ref{cor:ordinary-range}. The results here do not address the asymptotic Ramsey multiplicity of complete graphs.

The accompanying pure-stdlib Python suite (\texttt{code/}) independently checks finite algebraic identities, exact signed expansions of $t(F(\ell), W)$, exact rational evaluations of the theta counterexamples $\Theta(6,6,7)$ (gap $-1413120/5^{19}$) and $\Theta(4,4,3)$ (gap $-4456/8^{11}$), the Section~\ref{sec:growing-r} constant and schedule ledgers, the weighted-average inequality of Section~\ref{sec:lemma4}, the Corollary~\ref{cor:ordinary-range} palette-monotonicity identity, and the Corollary~\ref{cor:bmn-q15} convexity split. Two limitations are noted candidly:
\begin{enumerate}
\item None of the $618$ single-colour kernels in the three-colour palette suite (\texttt{palette.json}) exhibits an individual Sidorenko deficit; consequently, the $12{,}069$ three-colour palette tests do \emph{not} exercise the hard deficit-compensation regime of Theorem~\ref{thm:main-fixed-r}.
\item The accompanying negative controls are witness-pinning integrity checks (verifying that mutated certificate tables are rejected by both independent routes), not proofs of asymptotic inequalities. All eventual quantifiers rest on the analytic proofs in Sections~\ref{sec:lemma4}--\ref{sec:corollaries}.
\end{enumerate}

\end{document}